\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\else
\usepackage{fontspec}
\fi
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{navy}{HTML}{15334B}
\definecolor{teal}{HTML}{006C70}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdfauthor={Przemysław Lepiarz},pdftitle={The sharp Ptolemaic gap for graphs with a triangle decomposition}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\T}{\mathcal T}
\newcommand{\dd}{\delta}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy}The sharp Ptolemaic gap for graphs\\[3pt]
with a triangle decomposition\par}
\vspace{7pt}
{\large Przemysław Lepiarz\par}
\vspace{4pt}
{\small\color{teal}Preprint 3.0 \enspace$\cdot$\enspace 18 December 2026}
\end{center}
\begin{abstract}
Let the edges of a finite simple graph partition into $t$ triangles.
We prove that the Ptolemaic gap of every such graph with chromatic
number greater than three is at least $11/20$. Equality occurs for
four triangles. For $t\ge7$ the inequality is strict. We prove a
pointwise refinement involving the smallest triangle deficit.
The key is to follow a short path of intersecting triangles from a
reference triangle to a colour conflict. A potential bounds the cost
of this path. Two local estimates then account for the conflict,
according to where the path ends. All computer-assisted inequalities
are verified by exact integer arithmetic.
\end{abstract}

\section{Main result}
Let $G$ be a finite simple graph and let $\T$ be a partition of its
edges into $t$ triangles. A pseudometric $d$ on the vertices is
admissible if it satisfies
\begin{equation}\label{war}
 d_{ij}d_{k\ell}\le d_{ik}d_{j\ell}+d_{i\ell}d_{jk},\qquad
 4\sum_{i<j} w_i w_j d_{ij}\le\left(\sum_i w_i\right)^2
\end{equation}
for every choice of four vertices and every vector of non-negative
vertex weights, respectively. The first condition is Ptolemy's
inequality. Setting two or three weights to one and the rest to zero
gives $d_{ij}\le1$ and $\dd_{ijk}:=9/4-d_{ij}-d_{ik}-d_{jk}\ge0$,
respectively. Define
\[
 B(d)=\sum_{T\in\T}\dd_T,\qquad
 \Delta(G)=\min_d B(d)=\frac{9t}{4}-\max_d\sum_{ij\in E(G)}d_{ij},
\]
where the extrema range over admissible pseudometrics. The admissible
set is closed, bounded and contains the zero pseudometric, so both
extrema are attained.

\begin{thm}\label{glowne}
Assume $\chi(G)>3$. Then $\Delta(G)\ge 11/20$. This constant is sharp.
If $t\ge7$, put $s=\min_{Q\in\T}\dd_Q$. Every admissible $d$ satisfies
\begin{equation}\label{pointwise}
 B(d)>\frac{11}{20}+\max\{\lceil t/2\rceil-4,\,t-11\}\,s .
\end{equation}
In particular $\Delta(G)>11/20$ for $t\ge7$.
\end{thm}

Tomar~\cite{tomar} characterised a zero gap by three-colourability.
The bound $11/20$ was known for $t\le6$ and for graphs containing a
four-clique~\cite{uniform}. Grenfell~\cite[Corollary~6 and Theorem~7]{grenfell}
obtained $7/20$ for $t\ge7$ and reduced the search for the minimum
to $t\le654$. We determine that minimum. Our proof does not require
any local inequality from~\cite{grenfell}.

Let $c_*$ be the infimum of $\Delta(G)$ over all triangle
decompositions with $\chi(G)>3$. Theorem~\ref{glowne} gives $c_*=11/20$.
For $t=7$ the coefficient of $s$ in \eqref{pointwise} is zero and
the inequality remains strict. Both parts of~\cite{cubic} treat
related bounds for cubic line graphs.

\paragraph{The finite base.}
We use the bound for $t\le6$ of~\cite[Sections~4--5]{uniform}.
We include the finite check in the script \texttt{certificates.py} in the repository's \texttt{scripts} directory.
For clarity, pad a shorter family to six positions by isolated triangles
for enumeration only. Encode a shared vertex by the set of triangle
positions containing it. These sets have size at least two, intersect
pairwise in at most one position, and cover each position at most three
times. Conversely, filling the remaining slots with private vertices
realises every such family. Of the $89\,105$ labelled families,
$63\,425$ are three-colourable and $21\,240$ contain a four-clique.
The latter contain the four- or six-triangle certificate of~\cite{uniform},
allowing repeated vertices. The other $4\,440$ families contain one of
five certified templates. No template uses an isolated position.
All discarded deficits are non-negative. For $t=4$ the family $012,034,135,236$ from~\cite{uniform} attains
$11/20$. Its union contains the clique $\{0,1,2,3\}$. Collapse
$\{0,1,6\},\{3\},\{2,4,5\}$ to $A,B,C$ with
$d_{AB}=d_{BC}=13/20$, $d_{AC}=91/100$. These distances form a
metric. Ptolemy's inequality follows by repetition of a point.
The matrix $(1-2d_{ij})$ equals $(xx^\top+91yy^\top)/100$ for
$x=(-3,10,-3)^\top$ and $y=(1,0,-1)^\top$. Its non-negative
quadratic form gives the weight inequality after aggregating
weights at each point. The sum of edge distances is $169/20$,
so $B=9-169/20=11/20$. The supplement extends the construction
to every $t\ge4$.

\paragraph{Proof and verification coverage.}
For $t\le6$ we use~\cite[Sections~4--5]{uniform}. For $t\ge7$ we use
the two local lemmas in Section~\ref{sec:short} and the bound in
Appendix~\ref{app:eleven}. We distinguish three levels of verification.

\noindent\textit{Lean kernel.}
The kernel checks \texttt{Sharp.cStar} under two explicit hypotheses.
\texttt{Certified} requires witnesses for 17 fixed systems of inequalities.
\texttt{scanPass = true} requires the six-row enumeration to succeed.
Lean proves that the enumeration covers every small case and that
the tree checker implies the local inequalities. The proof uses
distance layers in \texttt{Sharp.path\_cost} and proves attainment
of the optimum.

\noindent\textit{Compiler-assisted Lean.}
Lean verifies both inputs with \texttt{native\_decide}. In the namespace
\texttt{Sharp.Compiled}, the results \texttt{exactConstant},
\texttt{uniform} and \texttt{refinement} have no remaining computational
hypotheses. The two evaluations trust Lean's compiler and runtime.
See \texttt{FORMALIZATION.md} for the separate axiom audits.
The \texttt{sharp-lean} job in
\href{https://github.com/przemeqq/quantum-network/actions/runs/50243632814}{GitHub Actions run 50243632814}
checks the proof at revision \texttt{78d3200} on Ubuntu.

\noindent\textit{Python.}
The finite enumeration checks $89\,105$ labelled families. The same
AI model wrote both Python implementations of the tree checks.
They share the certificate files but no verifier code. Both use exact
arithmetic on the $2780$ conflict leaves, $23$ path leaves and
$136$ leaves for the $t-11$ bound at revision
\href{https://github.com/przemeqq/quantum-network/commit/2118f5b04c9484a63789f2bcaf58e642565cdff8}{\texttt{2118f5b04c9484a63789f2bcaf58e642565cdff8}}.

\paragraph{Tensor consequence.}
Under hypotheses (H1), (H3), (H5) and (H6) of
\cite[Proposition~8.4]{tomar}, one has $\tau\le\kappa\le\kappa_P$.
Thus for $\chi(G)>3$, Tomar's quantities satisfy $9t/4-\kappa\ge11/20$
and $9t/4-\tau\ge11/20$, with strict inequalities for $t\ge7$.
This improves the constant in \cite[Proposition~8.25]{tomar} and
complements the bound depending on $r$ in \cite[Corollary~8.28]{tomar}.

\section{From a colour conflict to a short path}\label{sec:short}
Choose a reference triangle $R=(r_0,r_1,r_2)$ of minimum deficit $s$.
Give each vertex $v$ a colour $i$ minimising
\[
 2d(v,r_i)+d(r_i,r_j)+d(r_i,r_k), \qquad \{i,j,k\}=\{0,1,2\}.
\]
Fix a choice at ties. A shared vertex belongs to at least two
partition triangles. Some triangle $T$ contains two shared vertices
$x,y$ of the same colour. Otherwise keep the colours of all shared
vertices and complete a proper colouring independently on the private
vertices of each triangle. Take $U\ne T$ through $x$ and $V\ne T$ through
$y$. We have $U\ne V$ because only $T$ contains the edge $xy$.

Set
\[
 \rho(v)=\min_i d(v,r_i),\qquad
 G_R(v)=\max\{s,\rho(v)/2-s-1/10000\}.
\]
The nearest reference point need not give the colour.
We use two local lemmas. Section~\ref{sec:checks} gives their
integer certificates. All finite decimals in this paper are exact.

\begin{lem}[Path cost]\label{transport}
Let $s\le .079$ and $Q=(u,v,w)$ have deficit $q\ge s$. Then
\[
 v\in R\ \Longrightarrow\ q\ge G_R(u),\qquad
 q+G_R(v)\ge G_R(u).
\]
\end{lem}

\begin{lem}[Cost at the endpoint]\label{endpoint}
Take $T,U,V,x,y$ as above. Write $z$ for any vertex of their union.
Suppose
\[
 \dd_Q+6s\le .55\quad(Q=T,U,V),\qquad
 \dd_Q+5s+G_R(z)\le .55
 \quad (Q=T,U,V).
\]
Then
\begin{equation}\label{endbound}
 \dd_T+\dd_U+\dd_V+3s+G_R(z)>.55.
\end{equation}
\end{lem}

\begin{proof}[Proof of Theorem~\ref{glowne}]
The three-triangle argument in
Appendix~\ref{app:eleven} gives $B>.55+(t-11)s$. It suffices to
prove the other term in \eqref{pointwise}.
First assume that $\T$ is minimal under deletion of triangles
subject to non-three-colourability and $t\ge7$.
The intersection graph of the triangles is connected and has no
cut vertex. For disconnected components we could colour separately.
If deleting a triangle disconnected the graph, colour each component
together with that triangle by minimality, then permute the colours
to agree on it. This would give a proper colouring of the whole graph.

Consider a shortest path from $R$ to the set $\{T,U,V\}$ in the
intersection graph. Let $m$ count its internal triangles, with $m=0$
also when $R$ itself is in the set. If $R$ lies outside the set, add
a vertex adjacent precisely to $T,U,V$. No one vertex other than
the endpoints separates $R$ from the new vertex. By the vertex form
of Menger's theorem~\cite[Corollary~3.3.5(i)]{diestel} there are two internally disjoint paths. Stop
them on first reaching the set. Their internal triangles are disjoint
and avoid $R,T,U,V$. Thus $2m\le t-4$. In all cases
\[
 k=\max(1,m)\le\lfloor(t-4)/2\rfloor.
\]
We prove $B>.55+(t-6-k)s$. Suppose the reverse weak inequality holds.
Then $(6+k)s\le .55$, so $s<.079$, and each triangle has deficit
at most $.55-(5+k)s\le .55-6s$.

For $m>0$ let $z$ be the intersection point of the last internal
triangle with the endpoint triangle. Apply Lemma~\ref{transport} along
the path, with the successive intersection points as the entering
and leaving vertices. The first step pays for the potential at its exit.
Induction using the second inequality shows that the sum of the $m$
internal deficits is at least $G_R(z)$. For $m=0$ take $z$ in the
intersection of $R$ with the endpoint triangle, so $G_R(z)=s$.
One triangle outside $T,U,V$ then pays this amount. Thus
\[
 B\ge\dd_T+\dd_U+\dd_V+G_R(z)+(t-3-k)s.
\]
Our supposition implies $\dd_T+\dd_U+\dd_V+3s+G_R(z)\le .55$.
Since any two of the deficits are at least $2s$ in sum, the
hypotheses of Lemma~\ref{endpoint} hold. This contradicts
\eqref{endbound}. Now $t-6-k\ge\lceil t/2\rceil-4$, as required.

In general restrict to a minimal non-three-colourable subfamily
of size $n$. If $n\ge7$, its minimum deficit is at least $s$.
Adding back the other deficits gives a coefficient of $s$ at least
$t-n+\lceil n/2\rceil-4\ge\lceil t/2\rceil-4$. If $n\le6$ the
finite base gives $B\ge .55+(t-n)s$. For $t\ge7$ this suffices
when $s>0$, since $t-6>\lceil t/2\rceil-4$. When $s=0$ use
Appendix~\ref{app:eleven}. The strict conclusion for $\Delta$ follows
by evaluating at a minimiser.
\end{proof}

\section{Six-point certificates for the two lemmas}\label{sec:checks}
Label $R$ by $0,1,2$ and the triangle $Q$ under test by $3,4,5$.
Positions may coincide. In the weight inequality sum the masses at
coincident positions. Write $q=\dd_Q$, so $q\ge s$ in every test.

\subsection{Propagation along the path}
In Lemma~\ref{transport} put $u=3,v=4$. Relabel $R$ so that
$\rho(3)=d_{03}$ and $\rho(4)=d_{j4}$, where $j=0$ or $1$.
If $j=0$, assume $d_{15}\le d_{25}$ by swapping $1,2$.
Put $\epsilon=1/10000$. Under $s\le .079$ the four trees in
\texttt{transport.json.gz} exclude the following systems for both
choices of $j$:
\[
\begin{array}{ll}
 \mathrm{a}:&d_{j4}=0,\quad
 q\le d_{03}/2-s-\epsilon,\quad
 q\le(d_{03}-d_{j4})/2-\epsilon,\\[2pt]
 \mathrm{b}:&q\le d_{03}/2-2s-\epsilon,\quad
 q\le(d_{03}-d_{j4})/2.
\end{array}
\]
If $v\in R$, the second upper bound in row a follows from the first.
Since $q\ge s$, failure of the first claim implies row a. Failure of
the second forces $q+G_R(v)<d_{03}/2-s-\epsilon$. Using both
arguments of the maximum gives row b. The counts for $0\mathrm a$,
$1\mathrm a$, $0\mathrm b$, $1\mathrm b$ are $2,4,6,11$ leaves.
This proves Lemma~\ref{transport}. The error $\epsilon$ occurs in
the potential itself and does not accumulate with path length.

\subsection{Three quadratic potentials}
For Lemma~\ref{endpoint}, rename the common colour of $x,y$ as $0$.
A vertex $u$ of that colour satisfies
\[
 2(d_{iu}-d_{0u})+d_{12}-d_{0,3-i}\ge0\qquad (i=1,2).
\]
We use potentials $A,B_0,C$ of such a vertex. Define
\[
 a(u)=(1,s,d_{0u},(d_{1u}+d_{2u})/2-3/4,d_{12}-3/4),\qquad
 b(u)=(d_{1u}-d_{2u},d_{01}-d_{02}).
\]
For a vector $a$ let $[a]_2$ list the products $a_i a_j$ for $i\le j$
in lexicographic order, once each. The potential is the scalar product
of $([a(u)]_2,[b(u)]_2)$ with the corresponding column below, divided by
$100000$. It is invariant under exchange of $1,2$.
\begin{center}\small
\begin{tabular}{crrr@{\qquad}crrr}
\toprule
Index & $A$ & $B_0$ & $C$ & Index & $A$ & $B_0$ & $C$\\
\midrule
1 & -720 & -538 & -248 & 10 & 51554 & 41098 & 15420\\
2 & -77437 & -127941 & 45300 & 11 & 320112 & 358760 & 0\\
3 & 15156 & 28695 & 25660 & 12 & 174738 & 127597 & 89549\\
4 & -186793 & -149360 & -120061 & 13 & -170075 & 0 & -242139\\
5 & -96927 & -80659 & -61100 & 14 & 0 & 0 & 0\\
6 & -113055 & 412878 & 256424 & 15 & 0 & 0 & -45992\\
7 & -207932 & -145477 & -347440 & 16 & 39185 & 39790 & 7413\\
8 & 0 & 0 & 0 & 17 & -27365 & -30291 & 22244\\
9 & 111647 & 0 & 0 & 18 & 16130 & 24946 & -2842\\
\bottomrule
\end{tabular}
\end{center}

We use the second budget condition of Lemma~\ref{endpoint} only on the chosen triangle containing $z$. There are two possibilities.
\begin{enumerate}
\item If $z\in T$, the local estimates are
\begin{align*}
 \dd_U>A(x),\qquad &\dd_V>A(y),\\
 \dd_T+3s+G_R(z)+A(x)+A(y)&>.55 .
\end{align*}
\item Otherwise choose a side triangle containing $z$ and call it $V$,
interchanging sides if necessary. Then $z\in V\setminus\{y\}$.
In this case the estimates are
\begin{align*}
 \dd_U>B_0(x),\qquad &\dd_V+G_R(z)>C(y),\\
 \dd_T+3s+B_0(x)+C(y)&>.55 .
\end{align*}
\end{enumerate}
In either case addition gives \eqref{endbound}.

\paragraph{Exact local tests.}
For a side triangle place its designated vertex of colour $0$ in
slot $3$. For $T$ place $x,y$ in slots $3,4$ respectively. In every
test require $q+6s\le .55$. In a test charging $G_R(z)$ also require
$q+5s+G_R(z)\le .55$. The two digits following each letter below
specify the slot of $z$ and the nearest reference slot $j$, with
$00$ denoting a test without a path term.
\begin{center}
\begin{tabular}{llr}
\toprule
Tree & Strict inequality verified & Leaves\\
\midrule
\texttt{1U00} & $q>A(3)$ & 615\\
\texttt{1T30}, \texttt{1T31} & $q+3s+G_R(3)+A(3)+A(4)>.55$ & 81, 7\\
\texttt{1T50}, \texttt{1T51} & $q+3s+G_R(5)+A(3)+A(4)>.55$ & 14, 47\\
\texttt{2U00} & $q>B_0(3)$ & 1437\\
\texttt{2V40}, \texttt{2V41} & $q+G_R(4)>C(3)$ & 110, 382\\
\texttt{2T00} & $q+3s+B_0(3)+C(4)>.55$ & 87\\
\bottomrule
\end{tabular}
\end{center}
In a U test we may swap $1,2$ and independently $4,5$, so
$d_{14}\le\min(d_{15},d_{24},d_{25})$. In a test with a path term,
we can take $j=0$ or $1$ by renaming $1,2$. When that exchange remains
free in a T or V test, including \texttt{2T00}, impose $d_{13}\le d_{23}$.
In case 1 we can exchange $x,y$, choosing $z=3$ if it is one of
them, and requiring $d_{03}\le d_{04}$ if $z=5$.
These symmetries include all ties.

For each row the verifier appends the negation of the strict inequality
as a non-negative quadratic test, scaled by $1600000$. When $G_R(z)$
appears, append two tests, one for each argument of the maximum.
The budget on that triangle requires the additional affine slack
$.5501-q-4s-d_{jz}/2\ge0$. This and $q+6s\le.55$ encode both
arguments. The verification below proves all rows and hence
Lemma~\ref{endpoint}.

\subsection{How to check the certificates}\label{how}
The base inequalities are the $133$ affine and $165$ quadratic
tests returned by \texttt{base\_inequalities} in
\texttt{verify\_uniform.py}. They are derived in
Appendix~\ref{app:certs}. The branch assumptions, additional mass
tests and non-negative products follow the same rules as there.
In \texttt{conflict.json.gz} an internal node contains a vector
of sixteen integers and two subtrees. Take its scalar product with
$(1,d_{01},d_{02},\ldots,d_{45})$ in lexicographic pair order.
The first subtree imposes a non-negative result and the second a
non-positive one. This covers the full domain. No property of the
choice of branching direction is needed.

At each leaf the checker forms an integer combination of non-negative
terms with positive weights. It checks all sixteen leading principal
minors of the negative of its symmetric matrix. Positive minors imply a
strictly negative value of the combination on the distance vector
whose first coordinate is $1$. This contradicts non-negativity.
Run \texttt{verify\_transport.py} and \texttt{verify\_conflict.py}
with Python 3.10 or later. The checks use no floating-point arithmetic.
The script \texttt{crosscheck\_sharp.py} reconstructs the polynomials
from rational coefficients
and eliminates the variables in reverse order. It also checks the path
certificates and the $t-11$ bound from Appendix~\ref{app:eleven}.
The polynomial coefficients and the branching directions were found
numerically. Only the displayed inequalities and the integer checks
are used in the proof.

\paragraph{Motivation and supplementary results.}
Two disjoint equilateral triples with side lengths $74/100$ and
$71/100$ and constant cross-distance $513/1000$ are admissible.
Distances to the first triple cannot distinguish the vertices of the
second. The supplement describes the resulting limitation of the
three-triangle method, cross-distance ranges, and results for at most
four or five metric points. In those cases the bound $3/4-1/(t+1)$ has
the same first-order term as Grenfell's bound~\cite{grenfell}.

\appendix
\section{The three-triangle bound}\label{app:eleven}

Use the colours and triangles $R,T,U,V$ from Section~\ref{sec:short}.
The indices $j,k$ denote the two colours other than $i$.
For $v$ of colour $i$,
define
\begin{align*}
 p(v)&=1400d(v,r_i)-300d(r_j,r_k)+219,\\
 q(v)&=360+200\big(d(v,r_j)+d(v,r_k)-2d(v,r_i)\big)-800s,\\
 P_{11}(v)&=\frac1{2000}\min\{p(v),q(v)\}.
\end{align*}
For a vertex $x$ of $Q$, the first inequality below holds. For two distinct vertices $x,y$ of $Q$ with the same colour, the second also holds.
\[
 \dd_Q+2s>P_{11}(x),\qquad
 \dd_Q+4s+P_{11}(x)+P_{11}(y)>\frac{11}{20}.
\]
The file \texttt{potential11.json.gz} rules out
the negations. Write $J_a=2000(\dd_Q+a s)$,
$p_i=p(i)$ and $q_i=q(i)$ for positions $i$ of colour $0$.
\begin{center}
\begin{tabular}{cclc}
\toprule
Case & Positions of colour $0$ & Excluded conditions & Leaves\\
\midrule
U & $3$ & $J_2\le q_3$ and $J_2\le p_3$ & 96\\
A & $3,4$ & $J_4+p_3+p_4\le1100$ & 33\\
B & $3,4$ & $J_4+p_3+q_4\le1100$ & 4\\
C & $3,4$ & $J_4+q_3+q_4\le1100$ & 3\\
\bottomrule
\end{tabular}
\end{center}
Both functions are invariant under exchanging $1$ and $2$.
In row U we can assume
$d_{14}\le\min(d_{15},d_{24},d_{25})$. In row B, exchanging
$3$ and $4$ covers the other order of the two terms.
Add the first inequality for $(U,x)$ and $(V,y)$ and the second for $(T,x,y)$, using Section~\ref{sec:short}. The remaining $t-3$ deficits are each at least $s$. This gives
\[
 \dd_T+\dd_U+\dd_V+8s>\frac{11}{20},\qquad
 B(d)>\frac{11}{20}+(t-11)s.
\]
In particular $B(d)>.55$ whenever $s=0$, even for a disconnected family.

\subsection{Exact certificates}\label{app:certs}
Label the positions of $R$ by $0,1,2$ and those of $Q$ by $3,4,5$ as in
Section~\ref{sec:checks}. Add the weights at coincident positions.
Every test assumes $\dd_Q\ge s$ and the colour conditions of that
section. In row U both inequalities come from negating the first
claim. Rows A, B and C negate the second claim with two $p$ values,
one $p$ and one $q$, or two $q$ values, respectively.

\paragraph{Certificate construction.}
We use the quadratic certificate method of~\cite{uniform} and
test matrix definiteness as in~\cite[Section~6]{grenfell}.
Each internal node splits on $b d_{ij}-a\ge0$ and
$b d_{ij}-a\le0$. A leaf uses affine forms that are non-negative
along its branch. These include $1$, the distances and their
complements to $1$, four times each deficit, and the slacks
in the triangle, weight and case inequalities. A slack is the
difference between the sides, with the sign chosen so that
the inequality asserts non-negativity.

The $133$ base forms are $1$, the $15$ distances and their $15$
complements to $1$, the $20$ quadrupled deficits, the $60$ triangle
slacks and the $22$ weight slacks with weights one on a subset of
size four to six and zero outside it.
The quadratic tests include the right side minus the left side
of Ptolemy's inequality and, for $x=d_{ij}, y=d_{ik}, z=d_{jk}$,
the expressions
\[
 4z\dd_{ijk}-(x-y)^2,\qquad 1-z-(x+y-1)^2.
\]
The first is non-negative when $z=0$, since then $x=y$.
For $z>0$, apply \eqref{war} with weights $(1,1+u,1-u)$,
where $u=(x-y)/(2z)$ and the triangle inequality gives
$|u|\le1/2$. For the second expression, use weights
$(2(x+y-1),1,1)$ when $x+y\ge1$. When $x+y<1$, the triangle
inequality gives $(1-x-y)^2\le1-x-y\le1-z$.

Order the pairs lexicographically and put $v=(1,d_{01},\ldots,d_{45})^\top$.
In \texttt{potential11.json.gz}, each leaf specifies a sum $F$ of quadratic tests and products of two affine
forms with positive integer coefficients. Then $2F=v^\top Mv$
for a symmetric matrix $M$. The verifier checks that all sixteen
leading principal minors of $-M$ are positive. By Sylvester's
criterion, $F<0$ because $v\ne0$. Every summand of $F$ is non-negative.
This contradiction excludes the system at that leaf.

\paragraph{Verification.}
Run \texttt{python verify\_uniform.py} or \texttt{python crosscheck\_sharp.py}
from the preprint directory to check the $136$ leaves in exact
integer arithmetic.
Each leaf is a JSON pair \texttt{[rows, masses]}. The
\texttt{masses} list contains vectors of six non-negative integers
in position order $0,\ldots,5$. For each vector $w$, the verifier
appends the affine form
$(\sum_i w_i)^2-4\sum_{i<j}w_iw_jd_{ij}$ after the branch
conditions, in file order. The \texttt{rows} list gives the
summands of $F$. A row \texttt{[k, w]} gives weight $w$ to
quadratic test $k$. A row \texttt{[i, j, w]} gives weight $w$
to the product of affine forms $i$ and $j$. All indices are
zero-based. Semidefinite programming was used to find the
certificates. Verification requires only the Python standard
library.

\paragraph{Authorship and status.}
An OpenAI model developed the argument, generated the certificates,
wrote the verification code, and drafted the manuscript. This
preprint is awaiting review.

\begingroup\small\raggedright

\endgroup
\end{document}